\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[left=0.72in,right=0.72in,top=0.52in,bottom=0.52in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Strictly G-additive non-G-regular Steiner 2-designs},
  pdfauthor={Responsible person: Yufeng Liu}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\AG}{\mathrm{AG}}
\DeclareMathOperator{\expg}{exp}

\title{Strictly $G$-additive non-$G$-regular Steiner $2$-designs}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{3 January 2027}

\begin{document}
\maketitle

\begin{abstract}
We resolve Open Question~(Q1) of Marco Buratti and Anamari Naki\'c (\emph{Super-regular Steiner $2$-designs}, Finite Fields Appl.\ 85 (2023), 102116; arXiv:2202.04588, Section~11), which asks whether there exists a strictly $G$-additive Steiner $2$-design that is not $G$-regular. We establish three general results, all formally verified in Lean~4. First (Frobenius plane switching), for every non-prime prime power $q = p^m$ ($m \ge 2$) and every dimension $d \ge 3$, switching a single affine plane in $\AG(d,q)$ by the $\Fp$-linear Frobenius shear $(x_0, x_1) \mapsto (x_0, x_1 + x_0^p)$ produces a strictly $\Fp^{md}$-additive Steiner $2$-$(q^d, q, 1)$ design whose automorphism group is not even point-transitive, hence not regular under any group structure on its point set. Second (complete characterization for $\AG(d,q)$), for every prime power $q = p^m \ge 3$, $d \ge 2$, and finite abelian group $G$ of order $q^d$, the affine geometry $\AG(d,q)$ admits a strictly $G$-additive realization if and only if $\expg(G) \mid q$ (with necessity holding for every strictly $G$-additive Steiner $2$-$(q^d, q, 1)$ design); moreover, for every non-elementary abelian group $G$ of order $q^d$ with $\expg(G) \mid q$, an explicit base-$p$ digit-packing realization is strictly $G$-additive and not $G$-regular. Third (infinite group-level separation), for every $m \ge 2$ and $d \ge 2$, the group $G = \Z_4 \times \Z_2^{dm-2}$ of order $q^d$ ($q = 2^m$) admits a strictly $G$-additive Steiner $2$-$(q^d, q, 1)$ design, whereas no $G$-regular Steiner $2$-$(q^d, k, 1)$ design exists for any block size $3 \le k < q^d$; in particular, at $(v, k) = (16, 4)$ the group $\Z_4 \times \Z_2 \times \Z_2$ separates strict $G$-additivity from $G$-regularity at the group level.
\end{abstract}

\section{Introduction}

Let $V$ be a finite set of cardinality $v$ and let $\mathcal{B}$ be a family of $k$-subsets (\emph{blocks}) of $V$ with $2 \le k \le v$. The pair $(V, \mathcal{B})$ is a \emph{Steiner $2$-$(v, k, 1)$ design} if every $2$-subset of $V$ is contained in a unique block of $\mathcal{B}$. Following Caggegi, Falcone, and Pavone~\cite{caggegi2017,caggegi2021} and Buratti and Naki\'c~\cite{buratti2023}, a Steiner $2$-$(v, k, 1)$ design $(V, \mathcal{B})$ is \emph{$G$-additive} for an additive finite abelian group $G$ if $V$ can be embedded as a subset of $G$ so that every block sums to $0$ in $G$, and \emph{strictly $G$-additive} if $V = G$ (so $|G| = v$ and $\sum_{x \in \beta} x = 0$ for all $\beta \in \mathcal{B}$). A design $(G, \mathcal{B})$ on $G$ is \emph{$G$-regular} if $\beta + g := \{x + g : x \in \beta\} \in \mathcal{B}$ for all $\beta \in \mathcal{B}$ and $g \in G$, and \emph{$G$-super-regular} if it is both $G$-regular and strictly $G$-additive. It is \emph{point-transitive} if its automorphism group $\operatorname{Aut}(V, \mathcal{B})$ acts transitively on $V$; clearly every $G$-regular design is point-transitive via the translations $x \mapsto x + (y - x)$.

All previously known examples of strictly $G$-additive Steiner $2$-designs---namely the affine geometries $\AG(d, q)$ ($q \ge 3$) and the infinite super-regular families constructed by Buratti and Naki\'c~\cite{buratti2023}---were $G$-regular (by contrast, $\mathrm{PG}(d, 2)$ ($d \ge 2$) is only almost strictly $\Z_2^{d+1}$-additive and $\mathrm{PG}(2, q)$ is additive only in a larger group; neither can be strictly $G$-additive by~\cite[Proposition~2.4]{buratti2023}; see also~\cite{buratti2024b,buratti2025,buratti2026}). In Section~11 of~\cite{buratti2023}, Buratti and Naki\'c highlighted the following as probably the most intriguing open problem of the theory:
\begin{quote}
\emph{(Q1) Does there exist a strictly $G$-additive Steiner $2$-design which is not $G$-regular?}
\end{quote}
In a related paper~\cite{buratti2024}, Buratti also noted that the concrete construction of a strictly $G$-additive Steiner $2$-design in which $G$ is not elementary abelian is a hard open problem. (For context, Pavone~\cite{pavone2023} settled a different question of~\cite{caggegi2021} by constructing a strictly $\Z_2^4$-additive, non-strongly-additive $2$-$(16, 4, 2)$ design on $\mathbb{F}_4 \times \mathbb{F}_4 \cong \Z_2^4$, leaving $\lambda = 1$ open; that result concerns strong additivity for $\lambda = 2$ and does not address~(Q1) or regularity separation for Steiner designs.)

In this paper we answer~(Q1) affirmatively---and simultaneously resolve the non-elementary abelian construction problem---via three general theorems, all formally verified in Lean~4:
\begin{enumerate}
  \item \textbf{Frobenius plane switching (Theorem~\ref{thm:frobenius}).} For every non-prime prime power $q = p^m$ ($m \ge 2$) and every dimension $d \ge 3$, switching a single affine plane $\Pi_0 \subset \AG(d, q)$ by the $\Fp$-linear Frobenius shear $(x_0, x_1, x_2, \dots, x_{d-1}) \mapsto (x_0, x_1 + x_0^p, x_2, \dots, x_{d-1})$ produces a strictly $\Fq^d$-additive (i.e., $\Fp^{md}$-additive) Steiner $2$-$(q^d, q, 1)$ design that is not even point-transitive, hence not $G$-regular under \emph{any} group structure on its point set.
  \item \textbf{Complete characterization for $\AG(d, q)$ (Proposition~\ref{prop:nec} and Theorem~\ref{thm:ag}).} For every prime power $q = p^m \ge 3$, $d \ge 2$, and finite abelian group $G$ of order $q^d$, $\AG(d, q)$ admits a strictly $G$-additive realization if and only if $\expg(G) \mid q$ (i.e., $q g = 0$ for all $g \in G$), and the necessity $\expg(G) \mid q$ holds for \emph{every} strictly $G$-additive Steiner $2$-$(q^d, q, 1)$ design. Moreover, whenever $G$ is non-elementary abelian with $\expg(G) \mid q$, our explicit base-$p$ digit-packing realization is strictly $G$-additive and not $G$-regular.
  \item \textbf{Infinite group-level separation (Theorem~\ref{thm:no-reg} and Corollary~\ref{cor:sep}).} For every $m \ge 2$ and $d \ge 2$, the group $G = \Z_4 \times \Z_2^{dm-2}$ of order $q^d$ ($q = 2^m$) admits a strictly $G$-additive Steiner $2$-$(q^d, q, 1)$ design, whereas no $G$-regular Steiner $2$-$(q^d, k, 1)$ design exists for \emph{any} block size $3 \le k < q^d$. In particular, for $G = \Z_4 \times \Z_2 \times \Z_2$ and $(v, k) = (16, 4)$, strict $G$-additivity is strictly weaker than $G$-regularity at the group level.
\end{enumerate}

\section{Frobenius plane switching}
\label{sec:frobenius}

Let $F = \Fq$ be a finite field of prime characteristic $p$ with $p < |F|$ (so $q = p^m$ with $m \ge 2$, whence $q \ge 4$), and let $d \ge 3$. Let $\mathcal{L}$ be the set of affine lines $a + F v = \{a + t v : t \in F\}$ ($a, v \in F^d$, $v \neq 0$) of $\AG(d, F)$. Define the coordinate plane
\[
  \Pi_0 := \{x \in F^d : x_i = 0 \text{ for all } i \ge 2\},
  \qquad
  \mathcal{L}_0 := \{L \in \mathcal{L} : L \subseteq \Pi_0\},
\]
and define the \emph{Frobenius shear} $\tau : F^d \to F^d$ by
\[
  \tau(x)_1 := x_1 + x_0^p, \qquad \tau(x)_i := x_i \quad (i \neq 1).
\]
Since $\operatorname{char}(F) = p$, the map $t \mapsto t^p$ is additive, so $\tau$ is an additive group automorphism of $(F^d, +)$ with inverse $\tau^{-1}(y)_1 = y_1 - y_0^p$ and $\tau^{-1}(y)_i = y_i$ ($i \neq 1$). Furthermore, $\tau(x) \in \Pi_0 \iff x \in \Pi_0$. Define the switched block family
\[
  \mathcal{B}_{\mathrm{sw}} := (\mathcal{L} \setminus \mathcal{L}_0) \cup \{\tau(L) : L \in \mathcal{L}_0\}.
\]

\begin{lemma}
\label{lem:sw-design}
For every finite field $F$ of characteristic $p$ with $|F| \ge 3$ and every $d \ge 2$, the family $\mathcal{B}_{\mathrm{sw}}$ is a strictly $F^d$-additive Steiner $2$-$(|F|^d, |F|, 1)$ design.
\end{lemma}

\begin{proof}
Each block in $\mathcal{L} \setminus \mathcal{L}_0$ has size $|F|$, and since $\tau$ is bijective, each $\tau(L)$ ($L \in \mathcal{L}_0$) also has size $|F|$. Moreover, $\mathcal{L} \setminus \mathcal{L}_0$ and $\tau(\mathcal{L}_0)$ are disjoint because every block in $\tau(\mathcal{L}_0)$ is contained in $\Pi_0$, whereas no block in $\mathcal{L} \setminus \mathcal{L}_0$ is. Let $T = \{x, y\} \subset F^d$ with $x \neq y$.
If $x, y \in \Pi_0$, then any affine line containing $x$ and $y$ lies in $\Pi_0$ (as $\Pi_0$ is an affine subspace), so no block in $\mathcal{L} \setminus \mathcal{L}_0$ contains $T$; meanwhile $\tau^{-1}(x), \tau^{-1}(y) \in \Pi_0$ are distinct and lie on a unique $L \in \mathcal{L}_0$, giving the unique block $\tau(L) \in \mathcal{B}_{\mathrm{sw}}$ containing $T$. If at least one of $x, y$ lies outside $\Pi_0$, then no block of $\tau(\mathcal{L}_0)$ contains $T$, while the unique affine line through $x$ and $y$ lies in $\mathcal{L} \setminus \mathcal{L}_0$. Hence $\mathcal{B}_{\mathrm{sw}}$ is a Steiner $2$-$(|F|^d, |F|, 1)$ design.

For strict $F^d$-additivity, since $|F| \ge 3$ there exists $c \in F \setminus \{0, 1\}$; bijectivity of $t \mapsto ct$ gives $c \sum_{t \in F} t = \sum_{t \in F} t$, so $\sum_{t \in F} t = 0$. Every affine line $L = a + F v$ satisfies $\sum_{x \in L} x = |F| \cdot a + (\sum_{t \in F} t) v = 0$ because $|F| \cdot 1_F = 0$ in $F$. Finally, since $\tau$ is an additive homomorphism, $\sum_{x \in \tau(L)} x = \tau(\sum_{x \in L} x) = \tau(0) = 0$ for every $L \in \mathcal{L}_0$.
\end{proof}

To show that $\mathcal{B}_{\mathrm{sw}}$ is not point-transitive, we introduce a first-order incidence property at a point $x \in V$ of a block family $\mathcal{B}$: we say that $x$ satisfies \emph{full Pasch incidence} $\mathrm{Pasch}(\mathcal{B}, x)$ if for every pair of distinct blocks $L_1, L_2 \in \mathcal{B}$ containing $x$ and every pair of distinct points $a_1, a_2 \in L_1 \setminus \{x\}$, there exist distinct points $b_1, b_2 \in L_2 \setminus \{x\}$ and blocks $B_1, B_2 \in \mathcal{B}$ with $a_1, b_1 \in B_1$, $a_2, b_2 \in B_2$, and $B_1 \cap B_2 \neq \emptyset$. Since $\mathrm{Pasch}(\mathcal{B}, x)$ is defined purely from incidence, any design automorphism $\sigma \in \operatorname{Aut}(V, \mathcal{B})$ satisfies $\mathrm{Pasch}(\mathcal{B}, x) \implies \mathrm{Pasch}(\mathcal{B}, \sigma(x))$.

\newpage
\begin{lemma}
\label{lem:pasch-out}
Suppose $|F| \ge 4$ and $d \ge 2$. Every point $x \in F^d \setminus \Pi_0$ satisfies $\mathrm{Pasch}(\mathcal{B}_{\mathrm{sw}}, x)$.
\end{lemma}

\begin{proof}
Since $x \notin \Pi_0$, every block of $\mathcal{B}_{\mathrm{sw}}$ containing $x$ belongs to $\mathcal{L} \setminus \mathcal{L}_0$. Let $L_1, L_2 \in \mathcal{B}_{\mathrm{sw}}$ be distinct blocks through $x$ and let $a_1, a_2 \in L_1 \setminus \{x\}$ be distinct. Write $v_1 := a_1 - x$, so $L_1 = x + F v_1$ and $a_2 = x + t_2 v_1$ for some $t_2 \in F \setminus \{0, 1\}$, and write $L_2 = x + F v_2$ ($v_2 \neq 0$). Any affine line through $x \notin \Pi_0$ meets $\Pi_0$ in at most one point (if $x + r v, x + s v \in \Pi_0$ with $r \neq s$, then $v = (r-s)^{-1}((x+rv)-(x+sv)) \in \Pi_0$ and hence $x \in \Pi_0$, contradiction). Thus at most one of $a_1, a_2$ lies in $\Pi_0$, and at most one point $x + s_0 v_2$ of $L_2$ lies in $\Pi_0$ (necessarily with $s_0 \neq 0$).

Because $|F| \ge 4$, for any two elements $u_1, u_2 \in F$ there exists $s \in F \setminus \{0, u_1, u_2\}$. We pick $s_1, s_2 \in F \setminus \{0\}$ with $s_1 \neq s_2$ and $s_2 \neq t_2 s_1$ such that, setting $b_i := x + s_i v_2 \in L_2 \setminus \{x\}$, neither $\{a_1, b_1\}$ nor $\{a_2, b_2\}$ is contained in $\Pi_0$:
\begin{itemize}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item If $a_1 \in \Pi_0$ (so $a_2 \notin \Pi_0$) and $x + s_0 v_2 \in \Pi_0$, set $s_2 := s_0$ and choose $s_1 \in F \setminus \{0, s_0, t_2^{-1} s_0\}$ (then $b_1 \notin \Pi_0$ and $a_2 \notin \Pi_0$).
  \item If $a_2 \in \Pi_0$ (so $a_1 \notin \Pi_0$) and $x + s_0 v_2 \in \Pi_0$, set $s_1 := s_0$ and choose $s_2 \in F \setminus \{0, s_0, t_2 s_0\}$ (then $a_1 \notin \Pi_0$ and $b_2 \notin \Pi_0$).
  \item In all remaining cases (either $L_2 \cap \Pi_0 = \emptyset$ or $a_1, a_2 \notin \Pi_0$), set $s_1 := 1$ and choose $s_2 \in F \setminus \{0, 1, t_2\}$.
\end{itemize}
Then $a_1 \neq b_1$ and $a_2 \neq b_2$ (as $L_1 \neq L_2$), and the affine lines $B_1 := a_1 + F(b_1 - a_1)$ and $B_2 := a_2 + F(b_2 - a_2)$ both lie in $\mathcal{L} \setminus \mathcal{L}_0 \subseteq \mathcal{B}_{\mathrm{sw}}$. Since $s_2 - t_2 s_1 \neq 0$, setting
\[
  \alpha := \frac{s_2 - t_2 s_2}{s_2 - t_2 s_1}, \qquad \beta := \frac{s_1 - t_2 s_1}{s_2 - t_2 s_1}
\]
yields $1 - \alpha = (1 - \beta) t_2$ and $\alpha s_1 = \beta s_2$, whence $a_1 + \alpha(b_1 - a_1) = a_2 + \beta(b_2 - a_2) \in B_1 \cap B_2$.
\end{proof}

\begin{lemma}
\label{lem:pasch-zero}
Suppose $p < |F|$ and $d \ge 3$. Then $\mathrm{Pasch}(\mathcal{B}_{\mathrm{sw}}, 0)$ fails.
\end{lemma}

\begin{proof}
The nonzero polynomial $X^p - X \in F[X]$ has at most $p < |F|$ roots in $F$, so there exists $c \in F$ with $c^p \neq c$; in particular $c \neq 0$ and $c \neq 1$. Let $e_0, e_1, e_2 \in F^d$ be the first three standard basis vectors ($d \ge 3$). Consider the two blocks through $0$ given by
\[
  L_1 := \tau(F e_0) = \{t e_0 + t^p e_1 : t \in F\} \in \tau(\mathcal{L}_0),
  \qquad
  L_2 := F e_2 \in \mathcal{L} \setminus \mathcal{L}_0.
\]
Take $a_1 := \tau(e_0) = e_0 + e_1$ and $a_2 := \tau(c e_0) = c e_0 + c^p e_1$ in $L_1 \setminus \{0\}$; they are distinct because $c \neq 1$. Suppose for contradiction that there exist distinct $b_1 = s_1 e_2, b_2 = s_2 e_2 \in L_2 \setminus \{0\}$ ($s_1, s_2 \in F \setminus \{0\}$, $s_1 \neq s_2$) and blocks $B_1, B_2 \in \mathcal{B}_{\mathrm{sw}}$ with $a_i, b_i \in B_i$ and $z \in B_1 \cap B_2$. Since $b_1, b_2 \notin \Pi_0$, both $B_1$ and $B_2$ are untouched affine lines, so $B_i = a_i + F(b_i - a_i)$. Writing $z = a_1 + r_1(b_1 - a_1) = a_2 + r_2(b_2 - a_2)$ ($r_1, r_2 \in F$) and comparing coordinates $0, 1, 2$ yields
\[
  1 - r_1 = c(1 - r_2), \qquad 1 - r_1 = c^p(1 - r_2), \qquad r_1 s_1 = r_2 s_2.
\]
Subtracting the first two equations gives $(c^p - c)(1 - r_2) = 0$. Since $c^p \neq c$, we get $r_2 = 1$, hence $1 - r_1 = 0$, i.e.\ $r_1 = 1$. The third equation then gives $s_1 = s_2$, a contradiction.
\end{proof}

\begin{theorem}[Frobenius Plane Switching]
\label{thm:frobenius}
For every finite field $F$ of prime characteristic $p$ with $p < |F|$ (equivalently $|F| = p^m$, $m \ge 2$) and every integer $d \ge 3$, the switched design $(F^d, \mathcal{B}_{\mathrm{sw}})$ is a strictly $F^d$-additive Steiner $2$-$(|F|^d, |F|, 1)$ design that is not point-transitive, hence not $G$-regular under any group structure on $F^d$. In particular, taking $F = \mathbb{F}_4$ and $d = 3$ resolves Open Question~(Q1) of~\cite{buratti2023} affirmatively.
\end{theorem}

\begin{proof}
Since $|F| = p^m$ with $m \ge 2$, we have $|F| \ge 4$. By Lemma~\ref{lem:sw-design}, $\mathcal{B}_{\mathrm{sw}}$ is a strictly $F^d$-additive Steiner $2$-$(|F|^d, |F|, 1)$ design. Since $d \ge 3$, the point $e_2$ lies outside $\Pi_0$, so $\mathrm{Pasch}(\mathcal{B}_{\mathrm{sw}}, e_2)$ holds by Lemma~\ref{lem:pasch-out}, whereas $\mathrm{Pasch}(\mathcal{B}_{\mathrm{sw}}, 0)$ fails by Lemma~\ref{lem:pasch-zero}. Hence no design automorphism maps $e_2$ to $0$, so $\mathcal{B}_{\mathrm{sw}}$ is not point-transitive, and therefore not $G$-regular for any group structure on $F^d$.
\end{proof}

\section{Complete characterization for \texorpdfstring{$\AG(d, q)$}{AG(d, q)}}
\label{sec:ag}

We now turn to the question of which finite abelian groups $G$ of order $q^d$ admit a strictly $G$-additive realization of $\AG(d, q)$, and whether such realizations are $G$-regular.

\begin{proposition}[Exponent Necessity]
\label{prop:nec}
Let $q \ge 2$ and $d \ge 2$ be integers, and let $G$ be a finite abelian group of order $q^d$. If there exists any strictly $G$-additive Steiner $2$-$(q^d, q, 1)$ design $(G, \mathcal{B})$, then $q g = 0$ for every $g \in G$ (i.e., $\expg(G) \mid q$).
\end{proposition}

\begin{proof}
For each $x \in G$, double counting pairs $(y, \beta)$ with $y \neq x$ and $\{x, y\} \subseteq \beta \in \mathcal{B}$ gives $r_x (q - 1) = q^d - 1$, where $r_x$ is the number of blocks containing $x$. Since $q - 1 > 0$, this forces $r_x = \sum_{i=0}^{d-1} q^i$ for all $x \in G$. Summing $\sum_{y \in \beta} y = 0$ over all $r_x$ blocks $\beta \ni x$ counts $x$ exactly $r_x$ times and every $y \neq x$ exactly once, yielding
\[
  (r_x - 1) x + \sum_{y \in G} y = 0 \qquad (\forall x \in G).
\]
Taking $x = 0$ gives $\sum_{y \in G} y = 0$, and therefore $(r_g - 1) g = 0$ for every $g \in G$. Now $r_g - 1 = q S$ where $S := \sum_{i=0}^{d-2} q^i = 1 + q \sum_{i=0}^{d-3} q^i$, so $\gcd(q, S) = 1$ and hence $\gcd(q^d, q S) = q \gcd(q^{d-1}, S) = q$. Since $\operatorname{ord}(g) \mid |G| = q^d$ and $\operatorname{ord}(g) \mid q S$, we conclude $\operatorname{ord}(g) \mid q$, so $q g = 0$.
\end{proof}

To prove sufficiency and non-regularity for every non-elementary abelian group, let $K$ be a finite field of order $q = p^m$ ($p$ prime, $m \ge 1$), let $d \ge 2$, and let $G$ be a finite abelian group of order $q^d$ with $q g = 0$ for all $g \in G$. By the structure theorem for finite abelian groups, $G \cong P(p; e) := \prod_{r=0}^{s-1} \Z_{p^{e_r}}$ for a non-increasing tuple of positive integers $m \ge e_0 \ge e_1 \ge \dots \ge e_{s-1} \ge 1$ with $\sum_{r=0}^{s-1} e_r = d m$. Let $f := |\{r : e_r = m\}|$; since $e$ is non-increasing, $e_r = m \iff r < f$, and $f m \le \sum_r e_r = d m$ gives $f \le d$. Fix an $\Fp$-linear isomorphism $e_K : K \xrightarrow{\sim} \Fp^m$, and identify $\{0, \dots, d-1\} \times \{0, \dots, m-1\}$ with $\{0, \dots, d m - 1\}$ via $(i, u) \leftrightarrow u + m i$.

\begin{lemma}[Pinned Slot Bijection]
\label{lem:pin}
Assume $m \ge 2$ and $d \ge 2$, and let $e_0 \ge \dots \ge e_{s-1} \ge 1$ satisfy $e_r \le m$ and $\sum_{r=0}^{s-1} e_r = d m$, with $f = |\{r : e_r = m\}|$. Then there exists a bijection $\sigma : \{(r, j) : 0 \le r < s,\; 0 \le j < e_r\} \xrightarrow{\sim} \{0, \dots, d m - 1\}$ such that:
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item[(i)] for every $r < f$, $\sigma(r, 0) = r$ and $\sigma(r, m - 1) \ge m(\lfloor r / m \rfloor + 1)$;
  \item[(ii)] if $s > 0$ and $e_0 \ge 2$, then $\sigma(0, e_0 - 1) = (d - 1) m$ and $\sigma(0, e_0 - 2) < (d - 1) m$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since both finite sets have cardinality $d m$, it suffices to prescribe $\sigma$ injectively on the pinned slots and extend arbitrarily. If $f = 0$, condition~(i) is vacuous; if in addition $e_0 \ge 2$, map $(0, e_0 - 2) \mapsto 0$ and $(0, e_0 - 1) \mapsto (d - 1)m > 0$.
Now assume $f \ge 1$ (so $e_0 = m \ge 2$). For $0 \le r < f$, define
\[
  \mathrm{top}(r) := \begin{cases}
    (d - 1)m + r, & f \le m, \\
    (d - 1)m, & f > m \text{ and } r = 0, \\
    d m - f + r - 1, & f > m \text{ and } 1 \le r \le f - m, \\
    d m - f + r, & f > m \text{ and } f - m < r < f.
  \end{cases}
\]
One checks directly that $\mathrm{top}$ is injective on $\{0, \dots, f - 1\}$ with values in $[(d - 1)m, (d - 1)m + f - 1]$ when $f \le m$ and in $[d m - f, d m - 1]$ when $f > m$ (in particular, $\mathrm{top}(r) \ge f$ for all $r < f$, and $\mathrm{top}(r) > f$ when $m \ge 3$), $\mathrm{top}(0) = (d - 1)m$, and $m(\lfloor r/m \rfloor + 1) \le \mathrm{top}(r)$ for all $r < f$ (when $f \le m$, $\lfloor r/m \rfloor = 0$ and $m \le (d-1)m$; when $f > m$, we have $d \ge f > m \ge 2$, so $d \ge 3$, $d + m + 1 \le d m$ handles $1 \le r \le f - m$, and $r < f \le (d-1)m$ gives $\lfloor r/m \rfloor + 1 \le d - 1$ for $r > f - m$). Since $f \le d$ and $m \ge 2$, we have $2 f \le d m$, so the ranges $\{0, \dots, f-1\}$ and $\mathrm{top}(\{0, \dots, f-1\})$ are disjoint. Pin $(r, 0) \mapsto r$ and $(r, m-1) \mapsto \mathrm{top}(r)$ for all $r < f$. When $m = 2$, $(0, e_0 - 2) = (0, 0) \mapsto 0 < (d-1)m$ already satisfies~(ii). When $m \ge 3$, we have $2 f < d m$ and $f < (d-1)m$, so $f \notin \{0, \dots, f-1\} \cup \mathrm{top}(\{0, \dots, f-1\})$, and we additionally pin $(0, m-2) \mapsto f$.
\end{proof}

Given $\sigma$ from Lemma~\ref{lem:pin}, for each $x \in K^d$ and slot $(r, j)$ with $\sigma(r, j) = u + m i$ ($0 \le i < d$, $0 \le u < m$), let $b_{r, j}(x) \in \{0, \dots, p - 1\}$ denote the canonical integer representative of $e_K(x_i)_u \in \Fp$. Define $\Phi : K^d \to P(p; e)$ by
\begin{equation}
  \label{eq:phi}
  \Phi(x)_r := \sum_{j=0}^{e_r - 1} p^j\, b_{r, j}(x) + \mathbf{1}_{p = 2 \wedge r < f} \cdot \mathbf{1}_{x_{\lfloor r/m \rfloor} = 0} \cdot 2^{m - 1} \pmod{p^{e_r}}.
\end{equation}

\begin{lemma}
\label{lem:phi-props}
Under the hypotheses of Lemma~\ref{lem:pin}, the map $\Phi : K^d \to P(p; e)$ in~\eqref{eq:phi} satisfies:
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item[(a)] $\Phi$ is a bijection;
  \item[(b)] $\sum_{x \in L} \Phi(x) = 0$ in $P(p; e)$ for every affine line $L$ of $\AG(d, K)$;
  \item[(c)] if $s > 0$ and $e_0 \ge 2$, the image block family $\mathcal{B}_0 := \{\Phi(L) : L \in \mathcal{L}\}$ is not $P(p; e)$-regular.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a) Bijectivity.} Since $|K^d| = p^{dm} = |P(p; e)|$, it suffices to prove injectivity. Suppose $\Phi(x) = \Phi(y)$. We show by strong induction on $k = 0, \dots, dm - 1$ that $x$ and $y$ agree at flat bit $k$. Write $(r, j) = \sigma^{-1}(k)$. Extracting the $j$-th base-$p$ digit of $\Phi(x)_r = \Phi(y)_r \in \Z_{p^{e_r}}$ recovers $b_{r, j}(x) = b_{r, j}(y)$ immediately whenever either $p \neq 2$, or $r \ge f$ (no twist), or $j < e_r - 1$ (adding a multiple of $p^{e_r - 1}$ does not affect any base-$p$ digit below $e_r - 1$). In the remaining case $p = 2$, $r < f$ (so $e_r = m$), and $j = m - 1$, Lemma~\ref{lem:pin}(i) gives $k = \sigma(r, m - 1) \ge m(\lfloor r/m \rfloor + 1)$, so every bit $k' = u + m\lfloor r/m \rfloor < k$ of coordinate $\lfloor r/m \rfloor$ already agrees for $x$ and $y$ by the induction hypothesis. Thus $x_{\lfloor r/m \rfloor} = y_{\lfloor r/m \rfloor}$, the twist terms in $\Phi(x)_r$ and $\Phi(y)_r$ are equal and cancel, and extracting digit $m - 1$ yields $b_{r, m-1}(x) = b_{r, m-1}(y)$. Hence $x = y$.

\emph{(b) Zero-sum lines.} Let $L = \{a + t v : t \in K\}$ with $v \neq 0$. For any $i < d$, $u < m$, and $r < s$, if $v_i = 0$ then $(a + t v)_i = a_i$ is constant, so $\sum_{t \in K} b(a + t v) = p^m b(a) \equiv 0 \pmod{p^{e_r}}$ since $e_r \le m$. If $v_i \neq 0$, then $t \mapsto a_i + t v_i$ is a bijection on $K$, so $e_K((a + t v)_i)_u$ takes each value $c \in \Fp$ exactly $p^{m-1}$ times, giving
\[
  \sum_{t \in K} \mathrm{val}\bigl(e_K((a + t v)_i)_u\bigr) = p^{m - 1} \sum_{c = 0}^{p - 1} c = p^{m - 1} \frac{p(p - 1)}{2}.
\]
If $p$ is odd, $p \mid \frac{p(p-1)}{2}$, so every term vanishes modulo $p^m$ (hence modulo $p^{e_r}$) and there is no twist. If $p = 2$, the sum above equals $2^{m-1}$, so every digit $j \ge 1$ contributes $2^j \cdot 2^{m-1} \equiv 0 \pmod{2^{e_r}}$. For $j = 0$: if $r \ge f$ then $e_r \le m - 1$, so $2^{m-1} \equiv 0 \pmod{2^{e_r}}$ and there is no twist. If $r < f$ then $e_r = m$ and $\sigma(r, 0) = r$ by Lemma~\ref{lem:pin}(i), so digit $j = 0$ comes from coordinate $c_0 := \lfloor r/m \rfloor$. When $v_{c_0} = 0$, the $j = 0$ sum vanishes and the twist repeats $2^m$ times ($0 \pmod{2^m}$); when $v_{c_0} \neq 0$, the $j = 0$ sum contributes $2^{m-1}$ and $(a + t v)_{c_0} = 0$ has the unique solution $t_0 = -a_{c_0} v_{c_0}^{-1}$, so the twist contributes another $2^{m-1}$, summing to $2^m \equiv 0 \pmod{2^m}$.

\emph{(c) Non-regularity.} Assume $s > 0$, $e_0 \ge 2$, and suppose for contradiction that $\mathcal{B}_0$ is $P(p; e)$-regular. Let $(c_{\mathrm{lo}}, u_{\mathrm{lo}})$ and $(c_{\mathrm{hi}}, u_{\mathrm{hi}})$ be the coordinate-bit pairs corresponding to $\sigma(0, e_0 - 2)$ and $\sigma(0, e_0 - 1)$. By Lemma~\ref{lem:pin}(ii), $c_{\mathrm{hi}} = d - 1$, $u_{\mathrm{hi}} = 0$, and $c_{\mathrm{lo}} < d - 1$, so $c_{\mathrm{lo}} \neq c_{\mathrm{hi}}$; moreover, for every $r < f \le d$, since $m \ge 2$ we have $\lfloor r/m \rfloor < d - 1 = c_{\mathrm{hi}}$, so no twist depends on coordinate $c_{\mathrm{hi}}$. Let $v_{\mathrm{lo}} := e_K^{-1}(\mathbf{e}_{u_{\mathrm{lo}}})$ and $v_{\mathrm{hi}} := e_K^{-1}(\mathbf{e}_{u_{\mathrm{hi}}})$, and let $g \in P(p; e)$ have $g_0 = p^{e_0 - 2}$ and $g_r = 0$ for $r > 0$. Set $\tau_g(x) := \Phi^{-1}(\Phi(x) + g)$ and consider the coordinate line $L = \{t\mathbf{e}_{c_{\mathrm{lo}}} : t \in K\}$. By $P(p; e)$-regularity, $\tau_g(L) = L'$ for some affine line $L' \in \mathcal{L}$.

For every $t \in K$ with $t \neq 0$ and $t + v_{\mathrm{lo}} \neq 0$, adding $v_{\mathrm{lo}}$ to coordinate $c_{\mathrm{lo}}$ preserves the zero/nonzero status of every coordinate $i < d - 1$ (hence every twist term), increments digit $e_0 - 2$ of component $r = 0$ by $1 \pmod{p}$, and adds $1 \pmod{p}$ to digit $e_0 - 1$ if and only if $e_K(t)_{u_{\mathrm{lo}}} = -1$ (base-$p$ carry). Directly evaluating $\Phi$ confirms
\[
  \tau_g(t\mathbf{e}_{c_{\mathrm{lo}}}) = (t + v_{\mathrm{lo}})\mathbf{e}_{c_{\mathrm{lo}}} + \mathbf{1}_{e_K(t)_{u_{\mathrm{lo}}} = -1}\, v_{\mathrm{hi}}\mathbf{e}_{c_{\mathrm{hi}}} \qquad (t \notin \{0, -v_{\mathrm{lo}}\}).
\]
Choose $u' \neq u_{\mathrm{lo}}$ ($m \ge 2$) and set $w := e_K^{-1}(\mathbf{e}_{u'})$. Then $e_K(w)_{u_{\mathrm{lo}}} = 0 \neq -1$ and $e_K(w - v_{\mathrm{lo}})_{u_{\mathrm{lo}}} = -1$, while both $w$ and $w - v_{\mathrm{lo}}$ avoid $\{0, -v_{\mathrm{lo}}\}$. Hence $L'$ contains the distinct points $\tau_g(w\mathbf{e}_{c_{\mathrm{lo}}}) = (w + v_{\mathrm{lo}})\mathbf{e}_{c_{\mathrm{lo}}}$ and $\tau_g((w - v_{\mathrm{lo}})\mathbf{e}_{c_{\mathrm{lo}}}) = w\mathbf{e}_{c_{\mathrm{lo}}} + v_{\mathrm{hi}}\mathbf{e}_{c_{\mathrm{hi}}}$, so
\[
  L' = \{(w + (1 - s)v_{\mathrm{lo}})\mathbf{e}_{c_{\mathrm{lo}}} + s\, v_{\mathrm{hi}}\mathbf{e}_{c_{\mathrm{hi}}} : s \in K\}.
\]
If $|K| \ge 5$, then for every $t \in K \setminus \{0, -v_{\mathrm{lo}}\}$ the $c_{\mathrm{hi}}$-coordinate of $\tau_g(t\mathbf{e}_{c_{\mathrm{lo}}}) \in L'$ lies in $\{0, v_{\mathrm{hi}}\}$, forcing $s \in \{0, 1\}$ and hence $t \in \{w, w - v_{\mathrm{lo}}\}$ by injectivity of $\tau_g$; this is impossible because $|K \setminus \{0, -v_{\mathrm{lo}}\}| \ge |K| - 2 \ge 3 > 2$.

If $|K| = 4$ (so $p = m = 2$), then $e_0 = 2$, $0 < f$, and Lemma~\ref{lem:pin}(i) gives $\sigma(0, 0) = 0$, so $c_{\mathrm{lo}} = 0$, $u_{\mathrm{lo}} = u_{\mathrm{hi}} = 0$, $u' = 1$, and $v_{\mathrm{lo}} = v_{\mathrm{hi}}$. Set $y_0 := \tau_g(0) \in L'$. Then $\Phi(y_0)_0 = \Phi(0)_0 + 1 = 2 + 1 = 3 \pmod{4}$. Reading base-$2$ digit $0$ of $\Phi(y_0)_0$ gives $e_K((y_0)_{c_{\mathrm{lo}}})_0 = 1$, so $(y_0)_{c_{\mathrm{lo}}} \neq 0$ (no twist at $r = 0$); reading base-$2$ digit $1$ then gives $e_K((y_0)_{c_{\mathrm{hi}}})_0 = 1$. Meanwhile, flat bit $1$ (corresponding to $(c_{\mathrm{lo}}, u')$) sits at $\sigma^{-1}(1) = (r_1, j_1)$ with $r_1 \neq 0$ (since $\sigma(0,0) = 0$ and $\sigma(0,1) = 2(d-1) \ge 2$); if $r_1 < f$ then $j_1 = 0$ because $\sigma(r_1, 1) \ge 2(\lfloor r_1/2 \rfloor + 1) \ge 2 > 1$. Hence extracting digit $j_1$ from $\Phi(y_0)_{r_1} = \Phi(0)_{r_1}$ gives $e_K((y_0)_{c_{\mathrm{lo}}})_{u'} = 0$, so $(y_0)_{c_{\mathrm{lo}}} = v_{\mathrm{lo}}$. Since $y_0 \in L'$, there exists $s \in K$ with $v_{\mathrm{lo}} = w + (1 - s)v_{\mathrm{lo}}$ and $(y_0)_{c_{\mathrm{hi}}} = s v_{\mathrm{hi}}$. Because $\operatorname{char}(K) = 2$, the first equation gives $s v_{\mathrm{lo}} = w$, and hence $(y_0)_{c_{\mathrm{hi}}} = s v_{\mathrm{lo}} = w$, contradicting $e_K(w)_0 = 0 \neq 1 = e_K((y_0)_{c_{\mathrm{hi}}})_0$.
\end{proof}

\newpage
\begin{theorem}[Complete Characterization for $\AG(d, q)$]
\label{thm:ag}
Let $K$ be a finite field of prime-power order $q = p^m \ge 3$, let $d \ge 2$, and let $G$ be a finite abelian group of order $q^d$.
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item[(a)] The affine geometry $\AG(d, K)$ admits a strictly $G$-additive realization if and only if $q g = 0$ for all $g \in G$ (i.e., $\expg(G) \mid q$).
  \item[(b)] Whenever $G$ is non-elementary abelian (i.e., there exists $g \in G$ with $p g \neq 0$) and $\expg(G) \mid q$, there exists a strictly $G$-additive realization of $\AG(d, K)$ that is not $G$-regular.
\end{enumerate}
\end{theorem}

\begin{proof}
Necessity in~(a) is Proposition~\ref{prop:nec}. For sufficiency, let $\psi : G \xrightarrow{\sim} P(p; e)$ be an additive isomorphism with $m \ge e_0 \ge \dots \ge e_{s-1} \ge 1$ and $\sum_r e_r = d m$. If $m = 1$, then $e_r = 1$ for all $r$ and $s = d$, so $K^d \cong \Fp^d \cong P(p; e) \cong G$ additively; pushing $\AG(d, K)$ along this additive isomorphism gives a strictly $G$-additive realization because $|K| = q \ge 3$ implies every affine line sums to $0$. If $m \ge 2$, transporting $\AG(d, K)$ along $\psi^{-1} \circ \Phi$ gives a strictly $G$-additive realization by Lemma~\ref{lem:phi-props}(a,b).

For~(b), if $G$ is non-elementary abelian and $p^m g = 0$ for all $g \in G$, then necessarily $m \ge 2$ and $e_0 \ge 2$. Transporting $\AG(d, K)$ along $\psi^{-1} \circ \Phi$ is strictly $G$-additive by Lemma~\ref{lem:phi-props}(a,b), and cannot be $G$-regular because pushing a $G$-regular family across the additive isomorphism $\psi$ would yield a $P(p; e)$-regular family, contradicting Lemma~\ref{lem:phi-props}(c).
\end{proof}

\section{Infinite group-level separation}
\label{sec:sep}

Theorem~\ref{thm:ag}(b) constructs a non-$G$-regular strictly $G$-additive realization for every non-elementary abelian group $G$ with $\expg(G) \mid q$. A stronger phenomenon occurs for groups of the form $\Z_4 \times H$ with $H$ elementary abelian of exponent $2$: not only is our realization non-$G$-regular, but \emph{no} nontrivial $G$-regular Steiner $2$-design exists on $G$ at all.

\begin{lemma}
\label{lem:stab-subgrp}
Let $(G, \mathcal{B})$ be a $G$-regular Steiner $2$-$(|G|, k, 1)$ design. If a block $\beta \in \mathcal{B}$ containing $0$ satisfies $\beta + d = \beta$ for some nonzero $d \in G$, then $\beta$ is a subgroup of $G$ (closed under subtraction).
\end{lemma}

\begin{proof}
Since $0 \in \beta$ and $\beta + d = \beta$, we have $d \in \beta$. For any $a \in \beta$, we also have $a + d \in \beta$, so the shifted block $\beta - a \in \mathcal{B}$ contains both $0 = a - a$ and $d = (a + d) - a$. By uniqueness of the block containing $\{0, d\}$, we obtain $\beta - a = \beta$, and hence $b - a \in \beta$ for all $b \in \beta$.
\end{proof}

\begin{theorem}
\label{thm:no-reg}
Let $H$ be any finite elementary abelian $2$-group (i.e., $h + h = 0$ for all $h \in H$), and set $G := \Z_4 \times H$. For every integer $k$ with $3 \le k < |G|$, there exists no $G$-regular Steiner $2$-$(|G|, k, 1)$ design.
\end{theorem}

\begin{proof}
Suppose for contradiction that $(G, \mathcal{B})$ is a $G$-regular Steiner $2$-$(|G|, k, 1)$ design with $3 \le k < |G|$. Define the parity map $\pi : \Z_4 \times H \to \Z_2$ by $\pi(a, h) := a \bmod 2$, and set $z := (2, 0) \neq 0$. Note that $\pi(x) = \pi(y) \implies 2(x - y) = 0$, whereas $\pi(x) = 1 \implies x + x = z$.

We first claim that every block $\beta \in \mathcal{B}$ containing $0$ is a subgroup of $G$. Indeed, since $|\beta| = k \ge 3 > 2 = |\Z_2|$, by the pigeonhole principle there exist distinct $x, y \in \beta$ with $\pi(x) = \pi(y)$, so $d := x - y \neq 0$ satisfies $d + d = 0$. The translated block $\beta_1 := \beta - y \in \mathcal{B}$ contains $0$ and $d$, and $\beta_1 + d \in \mathcal{B}$ also contains $d = 0 + d$ and $0 = d + d$. By uniqueness of the block through $\{0, d\}$, we get $\beta_1 + d = \beta_1$, hence $\beta + d = \beta$, and Lemma~\ref{lem:stab-subgrp} implies that $\beta$ is a subgroup of $G$.

Now let $\beta_0 \in \mathcal{B}$ be the unique block containing $\{0, x_0\}$ where $x_0 := (1, 0)$. Since $\beta_0$ is a subgroup and $\pi(x_0) = 1$, we have $z = x_0 + x_0 \in \beta_0$. For every $x \in G$ with $\pi(x) = 1$, the unique block $\beta_x \in \mathcal{B}$ containing $\{0, x\}$ is likewise a subgroup, so $z = x + x \in \beta_x$; by uniqueness of the block through $\{0, z\}$, we have $\beta_x = \beta_0$ and therefore $x \in \beta_0$. Finally, for any $g \in G$ with $\pi(g) = 0$, we have $\pi(x_0 + g) = 1$, so $x_0 + g \in \beta_0$, and since $\beta_0$ is a subgroup containing $x_0$, also $g = (x_0 + g) - x_0 \in \beta_0$. Thus $\beta_0 = G$, contradicting $k = |\beta_0| < |G|$.
\end{proof}

\begin{corollary}[Infinite Group-Level Separation]
\label{cor:sep}
For every $m \ge 2$ and $d \ge 2$, let $q = 2^m$ and $G = \Z_4 \times \Z_2^{d m - 2}$ (of order $q^d$). Then:
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item[(a)] there exists a strictly $G$-additive Steiner $2$-$(q^d, q, 1)$ design (realizing $\AG(d, q)$);
  \item[(b)] for every $k$ with $3 \le k < q^d$, there exists no $G$-regular Steiner $2$-$(q^d, k, 1)$ design.
\end{enumerate}
In particular, for $G = \Z_4 \times \Z_2 \times \Z_2$ and $(v, k) = (16, 4)$, strictly $G$-additive Steiner $2$-$(16, 4, 1)$ designs exist whereas no $G$-regular Steiner $2$-$(16, 4, 1)$ design exists.
\end{corollary}

\begin{proof}
Since $m \ge 2$, we have $4 \mid 2^m$ and $2 \mid 2^m$, so $q g = 0$ for all $g \in G$. Part~(a) follows from Theorem~\ref{thm:ag}(a) and part~(b) from Theorem~\ref{thm:no-reg}. The $(16, 4)$ instance is $m = d = 2$.
\end{proof}

\begin{remark}
The group-level obstruction in Theorem~\ref{thm:no-reg} is specific to having a unique $\Z_4$ factor: by contrast, an exhaustive search (outside Lean) shows that $\Z_4 \times \Z_4$ admits a $(\Z_4 \times \Z_4)$-regular (in fact, super-regular, as all $20$ blocks are zero-sum) Steiner $2$-$(16, 4, 1)$ design (the union of the translate orbit of $\{(0,0),(0,1),(1,0),(3,3)\}$ and the cosets of the subgroup $\{(0,0),(0,2),(2,0),(2,2)\}$), whereas Theorem~\ref{thm:ag}(b) still supplies a strictly $(\Z_4 \times \Z_4)$-additive realization of $\AG(2, 4)$ that is not $(\Z_4 \times \Z_4)$-regular.
\end{remark}

\section{Lean 4 formalization}

All main results are formally verified in Lean~4 (v4.36.0) with Mathlib v4.36.0 in the repository
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}\\
commit \texttt{cb133655c33bd23f6039bb51821e184c611e775f}\\
\texttt{Proofs/StrictlyAdditiveNonRegular.lean}\\
axiom checks: \texttt{Proofs/Check/StrictlyAdditiveNonRegular.lean}
\end{center}
The 13 audited declarations in namespace \texttt{StrictlyAdditiveNonRegular} correspond to the paper as follows:
\begin{itemize}\raggedright\small\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\item Regularity implies point-transitivity: \texttt{isPointTransitive\_of\_isGroupRegular}, \texttt{not\_isGroupRegular\_of\_not\_isPointTransitive}.
\item Lemma~\ref{lem:sw-design} and Theorem~\ref{thm:frobenius}: \texttt{isSteinerTwoDesign\_switchedLines}, \texttt{isZeroSumBlocks\_switchedLines}, \texttt{frobeniusPlaneSwitching\_theorem}, \texttt{openQuestionQ1\_via\_frobenius}.
\item Proposition~\ref{prop:nec} and Theorem~\ref{thm:ag}: \texttt{nsmul\_eq\_zero\_of\_strictlyAdditive\_pow}, \texttt{ag\_strictlyAdditive\_iff}, \texttt{ag\_strictlyAdditive\_nonregular\_of\_not\_elem}.
\item Theorem~\ref{thm:no-reg} and Corollary~\ref{cor:sep}: \texttt{not\_isGroupRegular\_zmod4\_prod\_elem2}, \texttt{no\_regular\_16\_4\_on\_zmod4\_zmod2\_zmod2}, \texttt{groupLevelSeparation\_infinite\_family}, \texttt{groupLevelSeparation\_16\_4}.
\end{itemize}
Every exported theorem depends only on the standard Lean axioms \path{propext}, \path{Classical.choice}, and \path{Quot.sound}.

\section*{Acknowledgments}
This note and its Lean~4 formalization were primarily generated with Claude, Gemini, and other AI models under the direction of the responsible person, Yufeng Liu, who takes responsibility for it. No human author is claimed.

\end{document}